\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{enumitem,tikz}
\usepackage{hyperref}
\definecolor{darkblue}{rgb}{0.0,0,0.7}
\definecolor{darkred}{rgb}{0.68,0,0}
\definecolor{darkgreen}{rgb}{0,.28,0}
\definecolor{magenta}{rgb}{.36,0,.36}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,urlcolor=darkblue,
 pdfauthor={Igor Pak},pdftitle={The defect of the XYZ inequality is in \#P}}
\newcommand{\defn}[1]{\emph{\color{darkblue}#1}}
\newcommand{\defna}[1]{\emph{\color{darkred}#1}}
\newcommand{\defng}[1]{\emph{\color{darkgreen}#1}}
\newcommand{\defnm}[1]{\emph{\color{magenta}#1}}
\setlist[enumerate]{label=\textnormal{(\roman*)},ref={\roman*}}
\makeatletter
\def\th@plain{\thm@notefont{\normalfont}\itshape}
\def\th@definition{\thm@notefont{\normalfont}\normalfont}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\numberwithin{figure}{section}
\numberwithin{equation}{section}
\def\wh{\widehat}
\def\pp{\mathbb P}
\def\sm{\smallsetminus}
\def\de{\delta}
\def\si{\sigma}
\def\ep{\varepsilon}
\def\.{\hskip.06cm}
\def\ts{\hskip.03cm}
\newcommand{\ComCla}[1]{\textup{\textsf{#1}}}
\newcommand{\SP}{\ComCla{\#P}}
\newcommand{\one}{\mathbf{1}}
\title[The defect of the XYZ inequality]{The defect of the XYZ inequality is in \SP}
\author{Igor Pak}
\address[Igor Pak]{Department of Mathematics, UCLA, Los Angeles, CA 90095.}
\email{\texttt{pak@math.ucla.edu}}
\date{\today}

\begin{document}
\begin{abstract}
We give a combinatorial interpretation of the defect of Shepp's XYZ inequality
for linear extensions of finite posets.  This disproves a conjecture of the
author.  We use the interleavings of Brightwell and Trotter, and show how to
remove the rational weights in their proof.  The two main ingredients are
a Fourier expansion in the choices of rows and a rounding argument for
lattice paths.  We also obtain a short proof of Fishburn's sharp inequality.
\end{abstract}

\maketitle
\vskip-1.5cm

\section{Introduction}\label{s:intro}

\subsection{The XYZ inequality}
Let $P=(X,\prec)$ be a finite poset with $|X|=n$.  A \defn{linear extension}
of $P$ is a bijection $f:X\to\{1,\ldots,n\}$ such that $f(u)<f(v)$
whenever $u\prec v$.  Choose $f$ uniformly at random.
For distinct $x,y,z\in X$, suppose we learn that $x$ precedes $y$ in~$f$.  Does this increase
the probability that $x$ precedes~$z$?  Rival and Sands conjectured
that it does whenever
$x,y,z$ are pairwise incomparable, i.e.\ form an antichain.  Shepp proved the weak inequality, and
Fishburn proved strictness, see~$\S$\ref{ss:fish}.

Denote by $e(P)$ the number of linear
extensions of~$P$.  Write $P_{xy}$, $P_{xz}$ and $P_{xyz}$ for the posets
obtained by adding $x\prec y$, $x\prec z$ and both relations, respectively.
In this notation, Shepp's \defna{XYZ inequality}~\cite{She82} reads
\begin{equation}\label{eq:XYZ}\tag{XYZ}
 e(P)\.e(P_{xyz}) \ \ge\ e(P_{xy})\.e(P_{xz})\ts.
\end{equation}
The \defn{defect} of~\eqref{eq:XYZ} is the difference between the two sides.
Equivalently, it is $e(P)^2$ times the covariance of the indicators of the
two events above.  What does this difference count?

We use the notion of \defng{combinatorial interpretation}
in~\cite{Pak24}.  Recall that a function belongs to Valiant's class~$\SP$
if it counts witnesses of polynomial length verifiable in deterministic
polynomial time~\cite{Val79}.  The input poset is given explicitly.
In particular, a nonnegative integer $r$ computed in polynomial time
gives $r$ choices of a witness, namely the integers $0,\ldots,r-1$.
We use the usual binary encodings, with a unique encoding for each choice.

\smallskip
\begin{thm}\label{t:main}
Let $x,y,z$ be distinct elements of a finite poset~$P$.  Then
\[
 D(P;x,y,z) \ :=\ e(P)\.e(P_{xyz})\,-\,e(P_{xy})\.e(P_{xz})\ \in\ \SP\ts,
\]
where an inconsistent set of relations has zero linear extensions.
\end{thm}
\smallskip

The question was raised by Ikenmeyer and the author in
\cite[$\S$9.2, Question~(3)]{IP22}.  Theorem~\ref{t:main} disproves
Conjecture~6.4 in~\cite{Pak24}, restated in~\cite[Conj.~8.8]{CP25}.
In fact, computing $D$ is $\SP$-complete under polynomial-time Turing
reductions.  Indeed, put an antichain $\{x,y,z\}$ above every element
of an arbitrary poset $Q$.  Then $D=3\,e(Q)^2$, and the claim follows
from the theorem of Brightwell and Winkler~\cite{BW91}.

\smallskip
\subsection{Why is this difficult?}
Both sides of~\eqref{eq:XYZ} count pairs of linear extensions.
One would like to construct an injection from the pairs counted on the right into
those counted on the left, with an efficiently recognizable image.
Brightwell and Trotter~\cite[$\S$4]{BT02}
interleave the two orders below~$x$, and again above~$x$.
An interleaving merges two lists while preserving the order within each.  Forgetting
which row each letter came from reveals a symmetry.  Unfortunately,
different pairs give different numbers of interleavings.

For example, let $P$ be the antichain on $\{x,y,z\}$.  If $y,z$ are
both below $x$ in one order and above $x$ in the other, there is only
one way to interleave on each side.  If $x$ is in the middle in both
orders, there are four ways in all.  Thus the latter pairs have to be
counted with weight $1/4$.  In general there are two inverse binomial
coefficients, with possibly exponential denominators.

Our idea is to \defnm{round cumulative weights}.  Fix two orders
and look at all ways of interleaving them.  With our choice of cuts,
the possible stopping points form a staircase.  By rounding at its
vertices we preserve the total weight exactly.  The
difficulty is to do this simultaneously for all pairs of orders, in
polynomial time.  We choose the cuts so that each prefix (initial segment) is small enough
to count, yet has enough orders to absorb the rounding errors.

We begin with a Fourier expansion in the choices of rows
(Section~\ref{s:fourier}).  This gives both a quantitative form
of~\eqref{eq:XYZ} and a way to write the number of interleavings
of a prefix as a short sum (Section~\ref{s:cut}).  The rounding lemma
in Section~\ref{s:grid} allows us to treat each term of this sum
separately.  The counting rule is given in Section~\ref{s:proof}.
We return to the history of the problem in Section~\ref{s:final}.

\smallskip
\section{Interleaving two linear extensions}\label{s:fourier}

\subsection{Four rows}\label{ss:rows}
Write $E_{ij}$ for the number of linear extensions $f$ in which the
indicators of $f(y)<f(x)$ and $f(z)<f(x)$ are $i$ and $j$, respectively.
Expanding the products gives
\begin{equation}\label{eq:det}
 D \ =\ E_{11}\.E_{00}\,-\,E_{10}\.E_{01}\ts.
\end{equation}
If either comparison with $x$ is forced, then $D=0$.  If $y,z$ are
comparable, the second product vanishes.  We may thus assume that
$x,y,z$ form an antichain.

Following~\cite{BT02}, fix the sets $B$ and $A$ of elements below
and above $x$, respectively, in \emph{both} orders of a pair in~\eqref{eq:det}.
Let $S=X\sm(B\cup A\cup\{x\})$, so $y,z\in S$.  The three levels
$B,\ts S\cup\{x\},\ts A$ must be weakly increasing along~$P$, and
every element of $S$ must be incomparable with~$x$.  We consider
only partitions satisfying these conditions.

Give each $v\in S$ a sign $\si_v\in\{+1,-1\}$ according as it lies
below $x$ in the first or second order.  Comparable elements of $S$
have equal signs.  In~\eqref{eq:det} we have $\si_y=1$ and the sign
of the summand is $\eta=\si_y\si_z$.  Put $S_\pm=\{v\in S:\si_v=\pm1\}$.
Read the orders outwards from~$x$, interchanging them on the upper
side.  This gives two rows on each side, numbered $1$ and $2$.
\[
\begin{array}{c|cc}
 & \text{row 1 }(+) & \text{row 2 }(-) \\ \hline
 \text{below }x & B\cup S_+ & B\cup S_-\\
 \text{above }x & A\cup S_+ & A\cup S_-
\end{array}
\]
On the lower side use the order of $P$ on $B\cup S$, and on the upper
side the dual order on $A\cup S$.  An \defn{ideal} contains every predecessor of each of its elements.
Both rows are ideals in the indicated order.  We read each row by
successively deleting maximal elements, calling the elements letters.
Conversely, any four such orders reconstruct the pair uniquely.

Let $a=|A|$, $b=|B|$, $s=|S|$ and $k=|S_+|$.  Write
\begin{equation}\label{eq:bin}
 C(p,q)\,=\,\binom{p+q}{p}\ts,\qquad
 g_b(\si)\,=\,\frac{1}{C(b+k,b+s-k)}\ts,\qquad h\,=\,g_a\.g_b\ts.
\end{equation}
There are $C(p,q)$ ways to interleave two given rows of lengths $p,q$.
Thus $h$ is the weight of each pair of interleavings in the
Brightwell--Trotter proof.

\smallskip
\subsection{A Fourier calculation}\label{ss:four}
For the moment allow \emph{all} signs on $S$, including both choices
at~$y$.  For a function of signs indexed by a set $I$, write
\[
 F(\si)\,=\,\sum_{R\subseteq I}\wh F(R)\,\chi_R(\si)\ts,\qquad
 \chi_R(\si)\,=\,\prod_{v\in R}\si_v\ts,\qquad
 \wh F(R)\,=\,2^{-|I|}\sum_{\si} F(\si)\,\chi_R(\si)\ts.
\]
We call $\chi_R$ a character and $\wh F(R)$ its Fourier coefficient in $F$.  Write $F\succeq0$ if all $\wh F(R)\ge0$.  This property is preserved by
addition and multiplication, since, with $\triangle$ denoting symmetric difference, $\chi_R\chi_T=\chi_{R\triangle T}$.
It is also preserved by identifying variables, setting a variable
equal to~$1$, or summing over a variable.  In particular, we may impose
any number of equalities, since
$\one_{\{\si_u=\si_v\}}=(1+\si_u\si_v)/2\succeq0$.
Finally, $F\succeq0$ implies $\sum_{\si} F(\si)\ge0$, although
individual values may be negative.

\smallskip
\begin{lemma}\label{l:four}
For $\de=1/(2n)$, we have
\begin{equation}\label{eq:margin}
 (\eta-\de)\.h\ \succeq\ 0\ts.
\end{equation}
\end{lemma}
\begin{proof}
By symmetry, the Fourier coefficient $c_j$ of $g_b$ on a $j$-element
subset depends only on~$j$.  The odd coefficients vanish by changing
all signs.  We claim that
\begin{equation}\label{eq:rec}
 (2b+j+3)\.c_{j+2}\ =\ (j+1)\.c_j\ts,\qquad 0\le j\le s-2\ts.
\end{equation}
Indeed, fix $u\in S$ and denote the two restrictions $\si_u=\pm1$ by
$g^+$ and $g^-$.  Taking the ratio of consecutive binomial coefficients
in~\eqref{eq:bin} gives
\[
 (2b+s+1)\,(g^+-g^-)\ =\
 \Bigl(\sum_{v\ne u}\si_v\Bigr)(g^++g^-)\ts.
\]
Comparing coefficients on a set of size $j+1$ gives
$(2b+s+1)c_{j+2}=(j+1)c_j+(s-j-2)c_{j+2}$, as desired.

Thus $c_0>0$ and $1/(2b+3)\le c_{j+2}/c_j\le1$ for even $j\le s-2$.
In particular $g_b\succeq0$.  Multiplication by $\eta$ takes $R$ to
$R\triangle\{y,z\}$, changing its size by $0$ or $\pm2$.  Hence
\begin{equation}\label{eq:sing}
 (\eta-r_b)\.g_b\ \succeq\ 0\ts,\qquad r_b=\frac1{2b+3}\ts.
\end{equation}
Now $r_b\ge\de$ and $g_a\succeq0$, proving~\eqref{eq:margin}.
\end{proof}
\smallskip

\subsection{Forgetting the rows}\label{ss:forget}
On either side, record for each letter $v$ its remaining multiplicity
$\mu(v)\in\{0,1,2\}$.  A letter of multiplicity one carries the sign of its remaining row.  The two rows are ideals if and only if
\begin{enumerate}
\item $\{\mu\ge1\}$ and $\{\mu=2\}$ are ideals, and
\item comparable letters of multiplicity one have equal signs.
\end{enumerate}
Indeed, the two sets in~(i) are the union and intersection of the
rows.  Condition~(ii) settles the only remaining case of the ideal
condition.

\smallskip
\begin{lemma}\label{l:words}
Fix the initial and final multiplicities on one side.  Prescribe any
collection of words in the deleted letters, ignoring their rows.
The number of interleavings giving these words, as a function of the
initial and final signs, has nonnegative Fourier coefficients.
\end{lemma}
\begin{proof}
For a given word, check the final multiplicities and verify nonnegativity and~(i) at every step.  Use one variable for each letter during
the interval when its multiplicity is one.  A change $2\to1$
deletes from the row opposite to the new sign, and a change $1\to0$
deletes from the row of the old sign.  Thus the row choices are
determined.  They are legal precisely when the equalities in~(ii)
hold at every step, since the remaining rows must stay ideals.
Multiply the indicators of these equalities and sum over the internal
variables.  This proves the claim for one word, and we sum over words.
\end{proof}
\smallskip

For any four remaining rows let $N$ be the product of their extension
counts and $\mathcal C$ the product of the two binomial coefficients
counting interleavings.  Applying Lemma~\ref{l:words} to all words
exhausting each side, and identifying the required signs, gives
\begin{equation}\label{eq:CN}
 \mathcal C N\ \succeq\ 0\ts.
\end{equation}
Initially $\mathcal C=1/h$.  Multiply~\eqref{eq:CN} by~\eqref{eq:margin},
identify the required signs and set $\si_y=1$.  Summing over all
remaining signs gives
\begin{equation}\label{eq:strong}
 \sum_{\si} \eta N \ \ge\ \de\sum_{\si} N\ts.
\end{equation}
This already proves~\eqref{eq:XYZ} for each fixed partition.
Our task is to give a counting rule for the left hand side.

\section{Where to cut an interleaving}\label{s:cut}

\subsection{The stopping rule}
For a set of letters $U$ with its induced order, let $J(U)$ be the
number of ideals, including the empty ideal.  Write $e(U)$ for the number
of linear extensions of this induced order, with $e(\varnothing)=1$.
We will use
\begin{equation}\label{eq:ideals}
 2^{w(U)}\ \le\ J(U)\ \le\ (|U|+1)\,e(U)\ts,
\end{equation}
where $w(U)$ is the width, i.e.\ the largest size of an antichain.  Indeed, subsets of an antichain generate
distinct ideals, and every ideal is an initial segment of some linear
extension.  If $V\subseteq U$, every ideal of $V$ is the intersection with $V$ of the ideal it generates in $U$.  Thus $J(V)\le J(U)$.  Adding one letter at most doubles~$J$.

Fix $T=K n^6$, for a sufficiently large absolute integer $K$.
We can test whether $J(U)<T$ in polynomial
time by listing ideals up to the cutoff, starting with the empty ideal
and adjoining eligible elements.  Whenever $J(U)<2T$, we can compute
$e(U)$ in polynomial time by the usual recursion on ideals, deleting
a maximal element at each step, cf.~\cite{DDB06}.

Start with the lower side.  Let $L$ be the union of the two remaining
rows.  If $J(L)\ge T$, read the shortest prefix of the interleaving
for which the set $U$ of distinct letters read satisfies $J(U)\ge T$.
Remove this prefix and repeat with the remaining rows.  When $J(L)<T$,
leave the rest unread and apply the same procedure on the upper side.
At each cut, the last letter $c$ of the prefix occurs only once in it, and
\begin{equation}\label{eq:stop}
 J(U\sm\{c\})\ <\ T\ \le\ J(U)\ <\ 2T\ts.
\end{equation}

\smallskip
\subsection{The data at a cut}\label{ss:cut}
On the side under consideration, record the multiplicities $\mu$
at the start, $\nu$ at the end, and the last letter~$c$.
Thus $\nu\le\mu$, $U=\{v:\nu(v)<\mu(v)\}$, and $\mu(c)=\nu(c)+1$.
Just before the last step the multiplicities are $\nu+\one_c$, where $\one_c$ is the indicator of $\{c\}$.
Impose conditions~(i) and~(ii) of~$\S$\ref{ss:forget} at these
\emph{three} states, keeping the sign of each letter whose multiplicity remains one.  These tests, together with~\eqref{eq:stop}, suffice.

Indeed, fix the signs subject to these equalities.  Denote the starting
rows by $L_1,L_2$ and the rows after the cut by $L'_1,L'_2$.
The rows just before the last step are determined as well.  If $\mu(c)=1$, the letter $c$ keeps its initial sign until deletion.  If $\mu(c)=2$,
its final sign tells us which copy was deleted.
Let $F_1,F_2$ be the letters removed from the respective rows
\emph{before} this last step.  Put
\begin{equation}\label{eq:piece}
 i=|F_1|\ts,\qquad j=|F_2|\ts,\qquad E=e(F_1)\,e(F_2)\ts,\qquad
 M=E\.C(i,j)\ts.
\end{equation}
The rows at the three states are nested ideals.  Hence each $F_h$
contains all successors in $L_h$ of its elements, and $c$ is available in its specified row
after these deletions.  Any two descending orders of $F_1,F_2$ can
be interleaved arbitrarily, followed by~$c$.  By~\eqref{eq:stop}
there was no earlier cut.  Thus $M$ counts the possible prefixes, and
each works with every pair of orders of the remaining rows.

\smallskip
\begin{lemma}\label{l:piece}
For fixed multiplicities and last letter as above, identify the signs
required to be equal at the three states.  As a function of the resulting
variables we can compute in polynomial time an expansion
\begin{equation}\label{eq:expand}
 M\ =\ \sum_{R}\.a_R\,\chi_R\ts,\qquad a_R>0\ts.
\end{equation}
With $d=4^{w(U)}$, there are at most $d$ terms, and for every assignment of signs
\begin{equation}\label{eq:room}
 E\ \ge\ 16n^2 d\ts.
\end{equation}
\end{lemma}
\begin{proof}
Lemma~\ref{l:words} gives $M\succeq0$ by taking the words with the
prescribed last letter.  Only signs of letters in $U$ of multiplicity one
at the start or at the end can affect $F_1,F_2$.  At either end,
choosing one such letter for each distinct variable gives
an antichain.  Thus at most $2w$ variables suffice, where $w=w(U)$.
Evaluate~\eqref{eq:piece} on all their assignments and use the Fourier
formula in~$\S$\ref{ss:four}, omitting zero coefficients.  This is
polynomial time since $4^w\le J(U)^2<4T^2$ and $F_h\subseteq U$.

We need the more precise bound $d=O(\sqrt E)$.  Take an antichain
of size $w-1$ in $U\sm\{c\}=F_1\cup F_2$, assigning each of its
letters to a row containing it.  If the two parts have sizes $u,v$,
then $E\ge u!\,v!$, since any ordering of an antichain is possible.
Consequently
\[
 d\ =\ 4\cdot 4^u\,4^v\ \le\ 4\exp(16)\sqrt E\ts,
\]
where we used $16^u/u!\le\exp(16)$, and similarly for~$v$.
On the other hand, restricting an ideal to $F_1$ and $F_2$ gives
\[
 \tfrac12 K n^6\ \le\ J(U\sm\{c\})\ \le\ J(F_1)\,J(F_2)
 \ \le\ (n+1)^2 E\ts.
\]
Thus $\sqrt E\ge \tfrac12\sqrt K\,n^2$ for $n\ge3$, giving~\eqref{eq:room}
with, say, $K=10^{20}$.
\end{proof}

\smallskip
{\small
\begin{ex}\label{ex:four}
To illustrate~\eqref{eq:expand}, take four letters $u,v,t,c$ with
$t\prec u$, $t\prec v$ and no other relations.  Let $t$ occur twice
and the other letters once.  Read the whole word with $c$ last.
If $u,v$ have the same sign, there are two orders in their row before
$c$ and four ways to interleave with the other copy of $t$.
For opposite signs, the two rows before $c$ are chains of length two,
giving six interleavings.  Thus
\[
 M(\si)\ =\ 7+\si_u\si_v\ts.
\]
Both Fourier coefficients are positive, although the second term
takes both signs.  This example uses a cutoff of $6$ just for
illustration, since $J(\{u,v,t\})=5$ and $J(\{u,v,t,c\})=10$.
\end{ex}
}
\smallskip
\section{Rounding on a grid}\label{s:grid}

\subsection{The identity}
Fix the two starting rows $L_1,L_2$ on a side which is to be cut,
including their signs.  Let $\xi$ denote the data of a cut, namely
$F_1,F_2$, the last letter $c$ and its row.  Equivalently, $\xi$
specifies the final multiplicities, their signs and~$c$.  We sum only
over choices satisfying the conditions in~$\S$\ref{ss:cut}.
Write $p,q$ for the starting lengths, $p',q'$ for the lengths
after the cut, and keep the notation of~\eqref{eq:piece}.  Put
\begin{equation}\label{eq:prob}
 Q_\xi\ :=\ \frac{C(i,j)\.C(p',q')}{C(p,q)}\ts.
\end{equation}
For fixed complete row orders admitting $\xi$, this is the probability of $\xi$
under a uniform interleaving.  Indeed, there are $C(i,j)$ ways to
interleave the prefixes, one prescribed step, then $C(p',q')$ ways
to continue.

\smallskip
\begin{lemma}[{\rm \defn{Rounding lemma}}]\label{l:grid}
For any rational $\theta$, put $m=\lceil\theta+\de\rceil$, where
$\de=1/(2n)$.  There are integers $W_\xi$, each computable in polynomial
time from the given cut and $\theta$, such that
\begin{align}
 m\.e(L_1)\.e(L_2) \ &=\ \sum_\xi W_\xi\,e(L'_1)\,e(L'_2)\ts,\label{eq:tel}\\
 W_\xi\ &\ge\ \theta E Q_\xi\,+\,2d\ts.\label{eq:lower}
\end{align}
Here $d=4^{w(U)}$ for the given cut.
\end{lemma}
\smallskip

Both $\theta$ and $W_\xi$ may be negative.  The extra $2d$ in~\eqref{eq:lower}
allows us to round up each of the at most $d$ terms in~\eqref{eq:expand},
even for cuts of very small probability.

\smallskip
\subsection{Proof of Lemma~\ref{l:grid}}
Fix complete orders of the two rows.  Index the squares of a
$(p+1)\times(q+1)$ rectangle by their lower left corners $(i,j)$.
Mark a square if the union of the prefixes of lengths $i,j$ has fewer than $T$ ideals.
In the coordinatewise order the marked squares form an ideal that contains $(0,0)$ but omits $(p,q)$.  Their common boundary with the unmarked squares is a
staircase directed right and down, see Figure~\ref{fig:grid}.
The edge from $(i,j+1)$ to $(i+1,j+1)$ represents leaving the
marked square $(i,j)$ by a step in row~2.  The edge from $(i+1,j+1)$
to $(i+1,j)$ represents a step in row~1.  Thus the edges are exactly
the possible cuts for these row orders.

Let $X_u,Y_v$ be the positions of the $u$-th and $v$-th letters of
the two rows in a uniformly random interleaving.  At interior vertices set
\[
 H(u,v)\,=\,\pp[Y_v<X_u]\ts,\qquad
 G(u,v)\,=\,\frac{u+q+1-v}{p+q+2}\ts.
\]
Set both functions to $0$ at the beginning of the staircase (left or
top) and to $1$ at the end (bottom or right).  The increment of $H$
along an edge is $Q_\xi$.  For a rightward edge this is the probability
that exactly $i$ letters of row~1 precede $Y_{j+1}$, and similarly
for a downward edge.  The increment of $G$ is at least $1/(p+q+2)$.
These assertions include the case of an empty row.
\begin{figure}[ht]
\centering
\begin{minipage}[c]{0.39\textwidth}
\centering
\begin{tikzpicture}[x=.64cm,y=.64cm,font=\footnotesize]
\fill[blue!9] (0,0)--(5,0)--(5,1)--(3,1)--(3,3)--(1,3)--(1,4)--(0,4)--cycle;
\fill[blue!23] (2,2) rectangle (3,3);
\draw[step=1,black!38,thin] (0,0) grid (5,4);
\foreach \a in {0,1,2,3,4} \node at (\a+.5,-.36){$\a$};
\foreach \a in {0,1,2,3} \node at (-.35,\a+.5){$\a$};
\draw[very thick,blue!50!black] (1,4)--(1,3)--(3,3)--(3,1)--(5,1);
\draw[->,line width=1.15pt,blue!50!black] (2,3)--(2.8,3);
\draw[->,line width=1.15pt,blue!50!black] (3,3)--(3,2.2);
\fill (3,3) circle (2pt);
\node[above right,inner sep=2pt] at (3,3){$(3,3)$};
\node[above] at (1,4){$0$};
\node[right] at (5,1){$1$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{0.59\textwidth}
\small
For $p=4$ and $q=3$, consider the indicated ideal. The \mbox{two} arrows represent steps leaving the shaded square of prefix lengths $(2,2)$. At their common corner $H(3,3)=2/7$. The two increments are $6/35$ and $12/35$, respectively. Taking the same rounded value for both edges makes it cancel at this corner.
\end{minipage}
\caption{The boundary of the marked squares.  The axes index the two prefix lengths.}
\label{fig:grid}\end{figure}

Consider the function
\[
 V\ :=\ \theta H+(m-\theta)\,G\ts.
\]
Its increments sum to $m$, and each is at least
$\theta Q_\xi+\de/(p+q+2)$.  We will round $V$ at the vertices in such
a way that the increments still sum to $m$.

At an interior vertex $(u,v)$ of the staircase let $D_1,D_2$ be the prefix sets of
lengths $u-1,v-1$, respectively.  Put $L=e(D_1)\,e(D_2)$ and take
\begin{equation}\label{eq:rounded}
 \wh V(u,v)\ :=\ \frac{\lfloor L\.V(u,v)\rfloor}{L}\ts.
\end{equation}
Keep the endpoint values $0,m$.  The increments of $\wh V$ telescope
to $m$ for each pair of orders.  The
denominator in~\eqref{eq:rounded} will cancel when we sum over prefix orders.

Sum over all pairs of orders, grouping the edges by the data $\xi$ and
by the two orders of the suffixes.  For a fixed group the same edge
occurs for all $E$ orders of $F_1,F_2$.  At $(i+1,j+1)$ the two prefix sets are
$F_1,F_2$, so the sum of the rounded values is
$\lfloor E\.V(i+1,j+1)\rfloor$.  Writing $\min F_1$ for the minimal elements of $F_1$, we obtain at the other vertex of a rightward edge, if interior,
\begin{equation}\label{eq:floor}
 \sum_{t\in\min F_1}\.
 \big\lfloor e(F_1\sm\{t\})\,e(F_2)\.V(i,j+1)\big\rfloor\ts.
\end{equation}
Indeed, group the descending orders of $F_1$ by their last letter~$t$, necessarily a minimal element.
For a downward edge use $\min F_2$ and $V(i+1,j)$ instead.  At an endpoint the sum is $0$ or $mE$.

Let $W_\xi$ be the sum at the head of the edge minus the sum at its
tail.  This is an integer independent of both suffix orders.
Summing over them gives~\eqref{eq:tel}.  Each set of minimal elements
in~\eqref{eq:floor} is an antichain, so we used at most $1+w(U)\le d$
floors in all.  Since $p+q\le2n-2$, we obtain
\[
 W_\xi\ \ge\ \theta E Q_\xi+\frac{\de E}{p+q+2}-d
 \ \ge\ \theta E Q_\xi+2d\ts,
\]
by~\eqref{eq:room}.  Finally, the prefix counts are computable since
$J(U)<2T$.  To compute $H(u,v)$, count the interleavings having at
least $v$ letters of row~2 among the first $u+v-1$ positions by the
usual hypergeometric sum.  This proves the lemma. \qed

\smallskip
\section{Proof of Theorem~\ref{t:main}}\label{s:proof}

\subsection{A nonnegative integer}
Fix a partition $B,A,S$ as in~$\S$\ref{ss:rows}.  Our recursion keeps
the remaining multiplicities on both sides and a function $F$ of signs.
Initially $F=(\eta-\de)h$.
At each cut we multiply $F$ by one term $a_R\chi_R$ of~\eqref{eq:expand}.
Thus we need only store a positive rational number $\alpha$ and a
single character $\chi$ to write
\begin{equation}\label{eq:weight}
 F\ =\ \alpha\,\chi\,(\eta-\de)\,h\ts.
\end{equation}
As always, $h$ and $\eta$ refer to the initial signs of~$S$.

We keep all sign variables introduced at cuts, including those of
letters which have since disappeared.  Identify signs as prescribed
in~$\S$\ref{ss:rows} and~$\S$\ref{ss:cut}, and fix $\si_y=1$.  These equalities partition the variables into classes.  Each class has one free sign, except the class of $y$.  In particular, signs carried across a cut
are inherited, never chosen anew.

With $\mathcal C$ and $N$ as in~$\S$\ref{ss:forget}, consider the integer
\begin{equation}\label{eq:Phi}
 \Phi(F)\ :=\ \sum_{\si}\.\big\lceil \mathcal C F+\de\big\rceil N\ts,
\end{equation}
where the sum is over all assignments of the free signs.  We suppress
the row data.  Initially $\mathcal C h=1$, so the ceiling is $\eta$
and $\Phi(F)$ is the contribution of our partition to~\eqref{eq:det}.
The shift ensures that the ceiling exceeds $\mathcal C F$ by at least
$\de$ at every cut.  Thus at \emph{every} stage
\begin{equation}\label{eq:pos}
 \Phi(F)\ \ge\ \sum_{\si} F\cdot\mathcal C N\ \ge\ 0\ts.
\end{equation}
Indeed, $F\succeq0$ by~\eqref{eq:weight} and Lemma~\ref{l:four}, while
$\mathcal C N\succeq0$ by~\eqref{eq:CN}.

\smallskip
\subsection{One step of the recursion}
To prove the identity below, first fix the current signs.  Apply Lemma~\ref{l:grid} with
$\theta=\mathcal C F$ and $m=\lceil\theta+\de\rceil$.  For a cut
$\xi$, let $\mathcal C',N'$ be the products after the cut.  For each
term of~\eqref{eq:expand}, computed with just the local identifications
of~$\S$\ref{ss:cut}, put
\[
 F_R=F\.a_R\chi_R\ts,\qquad
 \theta_R=\mathcal C' F_R\ts,\qquad m_R=\lceil\theta_R+\de\rceil\ts.
\]
The crucial cancellation is
\begin{equation}\label{eq:sum}
 \sum_R\theta_R\
 =\ \theta\,\frac{\mathcal C'}{\mathcal C}\,M\
 =\ \theta\,\frac{C(p',q')}{C(p,q)}\,E\,C(i,j)\
 =\ \theta E Q_\xi\ts.
\end{equation}
Since $m_R-\theta_R<2$ for each of at most $d$ terms, we obtain
from~\eqref{eq:lower} a nonnegative integer computable in polynomial time
\begin{equation}\label{eq:r}
 r_\xi\ :=\ W_\xi-\sum_R m_R\ \ge\ 0\ts.
\end{equation}

Multiply~\eqref{eq:tel} by the two untouched row counts and substitute~\eqref{eq:r}.
This gives $mN=\sum_\xi r_\xi N'+\sum_{\xi,R}m_R N'$.

Now sum over the old signs.  In the second sum fix $(\nu,c)$.
Choosing the old signs and a compatible cut is equivalent to assigning
the signs at all three states in~$\S$\ref{ss:cut}.  Thus for each
$R$ we obtain exactly the sum defining $\Phi(F_R)$.  We conclude that
\begin{equation}\label{eq:tree}
 \boxed{\displaystyle
 \Phi(F)\ =\ \sum_{\si}\sum_{\xi} r_\xi\,N'
 \ +\ \sum_{(\nu,c)}\sum_R \Phi(F_R)\ts.}
\end{equation}
All summands are nonnegative by~\eqref{eq:pos} and~\eqref{eq:r}.
In the second sum keep distinct local indices $R$ even if further
identifications make their characters equal.

\smallskip
\subsection{Evaluating the final sum}\label{ss:last}
Suppose the union of the remaining rows on each side has fewer than $T$ ideals.
We can now compute~\eqref{eq:Phi} directly.  Enumerate the signs of
the letters of multiplicity one on both sides and of $y,z$, subject to
all identifications.  There are at most $4T^2$ choices by~\eqref{eq:ideals},
since representatives of distinct classes of these letters on each
side form an antichain.  For each choice $\mathcal C,N$ and $\eta$
are computable by the recursion on ideals in~$\S$3.1.

By~\eqref{eq:weight}, the other signs enter only through $k=|S_+|$ and
the value of $\chi$.  Keep a table indexed by $0\le k\le s$ and
$\ep=\pm1$, starting with the contributions of the fixed classes.
For each class still unassigned, with $j$ elements of $S$ and $\ell$ occurrences
in $\chi$, an entry at $(k,\ep)$ contributes its count to
\[
 (k+j,\ep) \qquad\text{and}\qquad (k,(-1)^\ell\ep)\ts.
\]
These correspond to the choices $+1$ and $-1$ for the class.  For
each final entry evaluate the ceiling in~\eqref{eq:Phi} before
multiplying by the count in that entry and by~$N$.  This computes
$\Phi(F)$ in polynomial time, even if there were no cuts.

\smallskip
\subsection{What do we count?}
Guess $B,A,S$ and check the conditions in~$\S$\ref{ss:rows}.  As long as a cut is called for, choose
one of the two sums in~\eqref{eq:tree}.
\begin{enumerate}
\item For the first sum, guess the free signs, a cut $\xi$, an integer
$0\le t<r_\xi$, and four orders completing the remaining rows after
the cut.  Verify these data and stop.
\item For the second sum, guess $\nu,c$ and a set $R$ occurring in~\eqref{eq:expand}.
Check the cut, update the rows and the equalities among signs, replace $F$ by $F_R$,
and continue.
\end{enumerate}
When no further cut is required, compute $\Phi(F)$, guess an integer $0\le t<\Phi(F)$ and stop.
No internal orders of the prefixes are guessed.

In~(i) we use the entire expansion at the chosen cut to compute
$r_\xi$.  In~(ii) we choose the index without guessing any signs.
The verifier checks the order of the sides, the stopping
rule and the three states of each prefix.  It recomputes the local
Fourier expansions.  There are at most $2n-2$ cuts.  The counts in
one prefix are at most $(2n)!$ and the Fourier formula divides by a
power of two with at most $2n+1$ bits.  All products and table entries
therefore have polynomial bit length.  The witnesses have polynomial
length and the verifier runs in polynomial time.  By~\eqref{eq:tree}
the number of witnesses is exactly the desired defect. \qed

\smallskip

\section{Final remarks and historical notes}\label{s:final}

\subsection{The original question}
The \defna{XYZ conjecture} is Problem~3.1 in the proceedings of the 1981 Banff Symposium on Ordered Sets~\cite[p.~806]{Riv82}.
Bill Sands, speaking also for Ivan Rival, explained that the question
grew out of the work of Graham, Yao and Yao~\cite{GYY80} on sorting
under partial information.  For two disjoint chains, they showed that
imposing comparisons from the first chain to the second cannot
decrease the probability of any one such comparison.
Shepp~\cite{She80} proved their conjectured extension to two disjoint
posets by the Fortuin--Kasteleyn--Ginibre (FKG) inequality.  For a related result on two chains
see Kleitman and Shearer~\cite{KS81}.  The point of the new question was that one
could start with \emph{any} poset, provided the comparisons had the
same first element.

The printed problem also asks about strictness.  A bracketed note
already announces Shepp's solution of the weak inequality.  In his
proof~\cite{She82}, one replaces a linear extension by an order
preserving map $f:X\to\{1,\ldots,t\}$.  The key is to order the maps
coordinatewise in
\[
 \bigl(-f(x),\ts(f(v)-f(x))_{v\ne x}\bigr)\ts.
\]
This makes both events increasing on a distributive lattice.  One
applies the FKG inequality~\cite{FKG71} and lets $t$ tend to infinity,
see also~\cite[pp.~125--126]{Gra83}.  In this limit ties disappear,
and each linear extension is represented by the same number
$\binom{t}{n}$ of injective maps.

\smallskip
\subsection{Fishburn's inequality}\label{ss:fish}
In 1984, Fishburn~\cite{Fis84} settled the strictness question by
two applications of the Ahlswede--Daykin inequality~\cite{AD78}.
In our notation, his result is
\begin{equation}\label{eq:fish}
 E_{10}\.E_{01}\ \le\ \lambda_n\,E_{11}\.E_{00}\ts,\qquad
 \lambda_n\ =\
 \begin{cases}
 (n-1)^2/(n+1)^2 & \text{for $n$ odd,}\\
 (n-2)/(n+2) & \text{for $n$ even.}
 \end{cases}
\end{equation}
Take a chain on $n-2$ elements, put $x$ as close to the middle as
possible, and add two isolated elements $y,z$.  This gives equality.

Brightwell and Trotter~\cite[pp.~317--320]{BT02} gave a combinatorial
proof of~\eqref{eq:fish}.  After fixing a pattern of interleavings
they paired complementary assignments of the free components.
Their numerical estimate is Lemma~4.1 in~\cite{BT02}, proved in the
appendix there.  Let us show how the sharp constant falls out of
the calculation in~$\S$\ref{ss:four}.

Indeed, multiply~\eqref{eq:sing} by $\eta$ and use $\eta^2=1$.
It follows that
\[
 g_b=(1+r_b\eta)\,f_b\ts,\qquad
 f_b:=\frac{(1-r_b\eta)\,g_b}{1-r_b^2}\ \succeq\ 0\ts.
\]
Doing the same for $g_a$ gives
\[
 h=(1+r_a r_b)(1+\rho\eta)\,f_a f_b\ts,\qquad
 \rho=\frac{r_a+r_b}{1+r_a r_b}\ts.
\]
Thus $(\eta-\rho)h\succeq0$, since
$(\eta-\rho)(1+\rho\eta)=(1-\rho^2)\eta$.
Use $\rho$ in place of $\de$ in~\eqref{eq:strong}.  For each partition
the negative contribution in absolute value is at most
\[
 \frac{1-\rho}{1+\rho}\ =\ \frac{a+1}{a+2}\cdot\frac{b+1}{b+2}
 \ \le\ \lambda_n
\]
times the positive contribution.  The product is largest when
$a+b=n-3$ and $|a-b|\le1$, by monotonicity and log-concavity of
$(j+1)/(j+2)$.  This proves~\eqref{eq:fish}.

\smallskip
\subsection{Average height}
Immediately following the XYZ conjecture on the same page
of~\cite{Riv82}, Peter Winkler posed Problem~3.2 and noted that
XYZ implies his strong average height conjecture.  His observation gives a further
counting rule.  Write $H(P,x)$ for the average position of $x$ in
a uniform linear extension, cf.~\cite{Win82} and~\cite[$\S$8.4]{CP25}.

\smallskip
\begin{cor}\label{cor:height}
For incomparable $x,y$ in $P$, we have
\[
 e(P_{yx})\.e(P_{xy})\,
 \bigl(H(P_{yx},x)-H(P_{xy},x)-1\bigr)\ \in\ \SP\ts.
\]
\end{cor}
\begin{proof}
The position of $x$ is one plus the number of elements preceding it.
The contribution of $y$ to the difference of the two averages is one.
For every other $z\ne x,y$, multiplying the difference of the two
conditional probabilities of $z$ preceding $x$ by $e(P_{yx})e(P_{xy})$
gives precisely $D(P;x,y,z)$.  Thus the displayed expression is
$\sum_{z\in X\sm\{x,y\}}D(P;x,y,z)$.  Guess $z$ and apply Theorem~\ref{t:main}.
\end{proof}

\subsection{Double counting}
For the connection with \textsc{BipartiteUnbalance} in~\cite[$\S$8.2(f) and p.~72]{IP22}, consider a bipartite
graph with vertex classes $V_-$ and $V_+$ and no isolated vertices.
Write $d(u)$ for the degree of $u$.  If $d(u)\ge d(v)$ on every edge $uv$, where $u\in V_-$ and $v\in V_+$,
then
\[
 |V_+|-|V_-|\ =\ \sum_{uv}\Bigl(\frac1{d(v)}-\frac1{d(u)}\Bigr)
 \ \ge\ 0\ts.
\]
If circuits specify the graph, the sum may have exponentially many
terms.  How can we count their sum even when each degree is easy to
compute?  In our proof the degrees correspond to the numbers of
interleavings.  We can round because interleavings are lattice paths
and we can count the prefix orders at each cut.

Can one prove~\eqref{eq:XYZ} by an injection whose image is recognizable
in polynomial time?  Does the defect of~\eqref{eq:fish} belong to~$\SP$
after clearing the denominator of $\lambda_n$ in lowest terms?
The margin in~\eqref{eq:strong} used for rounding can vanish in the sharp inequality.

\subsection{Effective subtraction}\label{ss:finrem-effective}
In the paper, we use the \defn{effective subtraction} of Pak--Robichaux 
\cite[$\S$9.4]{PR25}.
Recall that $\ComCla{FP}$ denotes the class of integer-valued functions
computable in polynomial time, and $\ComCla{GapP}_{\ge0}$ denotes
the class of nonnegative differences of two $\SP$ functions.
In~\cite[$\S$1.5]{PS26}, the author and Slonim describe the idea as follows.
\begin{quote}
The proof is based on the \emph{effective subtraction}, which is the following
simple idea that has not been employed until now.  Suppose you have a counting
formula $f-g\in\ComCla{GapP}_{\ge0}$, where $f,g\in\SP$.  Suppose also that
$f=f'+h$ where $f'\in\SP$, $h\in\ComCla{FP}$, and $h\ge g$.  Then
$(f-g)=f'+(h-g)\in\SP$.
\end{quote}
Note that the inequality $h\ge g$ alone does not give a counting rule for $h-g$.
For example, it suffices that the witnesses counted by $g$ form a
polynomial-time recognizable subset of a polynomial-time recognizable
family of $h$ objects of polynomial bit length.  In our proof, the
subtraction in~\eqref{eq:r} is between two integers computed in
polynomial time.

\vskip.2cm

\textcolor{blue}{
\subsection*{AI disclaimer}
Except for mild editing by the author, this paper is fully written by
ChatGPT-6 Astra Pro.  Except for a few carefully chosen prompts and 
potentially helpful suggestions, the author made no mathematical 
contribution to the paper and takes no credit for obtaining them.  
Swee Hong Chan and I plan to turn this writeup into a human readable 
paper, and explore further its implications.  
}


\vskip.6cm

{\footnotesize
\begin{thebibliography}{abcdefgh}

\bibitem[AD78]{AD78}
Rudolf~Ahlswede and David~E.~Daykin,
An inequality for the weights of two families of sets, their unions and intersections,
\emph{Z.~Wahrsch.\ Verw.\ Gebiete}~\textbf{43} (1978), 183--185.

\bibitem[BT02]{BT02}
Graham~R.~Brightwell and William~T.~Trotter,
A combinatorial approach to correlation inequalities,
\emph{Discrete Math.}~\textbf{257} (2002), 311--327.

\bibitem[BW91]{BW91}
Graham~Brightwell and Peter~Winkler,
Counting linear extensions, \emph{Order}~\textbf{8} (1991), 225--242.

\bibitem[CP25]{CP25}
Swee~Hong~Chan and Igor~Pak,
Linear extensions of finite posets,
\emph{EMS Surv.\ Math.\ Sci.} (2025), published online,
\href{https://doi.org/10.4171/EMSS/97}{doi:10.4171/EMSS/97}.

\bibitem[DDB06]{DDB06}
Karel~De~Loof, Hans~De~Meyer and Bernard~De~Baets,
Exploiting the lattice of ideals representation of a poset,
\emph{Fund.\ Inform.}~\textbf{71} (2006), 309--321.

\bibitem[Fis84]{Fis84}
Peter~C.~Fishburn,
A correlational inequality for linear extensions of a poset,
\emph{Order}~\textbf{1} (1984), 127--137.

\bibitem[FKG71]{FKG71}
Cornelis~M.~Fortuin, Pieter~W.~Kasteleyn and Jean~Ginibre,
Correlation inequalities on some partially ordered sets,
\emph{Comm.\ Math.\ Phys.}~\textbf{22} (1971), 89--103.

\bibitem[Gra83]{Gra83}
Ronald~L.~Graham,
Applications of the FKG inequality and its relatives,
in \emph{Mathematical programming, the state of the art} (Bonn, 1982),
Springer, Berlin, 1983, 115--131.

\bibitem[GYY80]{GYY80}
Ronald~L.~Graham, Andrew~C.~Yao and F.~Frances~Yao,
Some monotonicity properties of partial orders,
\emph{SIAM J.\ Algebraic Discrete Methods}~\textbf{1} (1980), 251--258.

\bibitem[IP22]{IP22}
Christian~Ikenmeyer and Igor~Pak,
What is in~$\SP$ and what is not?, preprint (2022), 82~pp.,
\href{https://arxiv.org/abs/2204.13149}{\texttt{arXiv:2204.13149}},
extended abstract in \emph{Proc.\ 63rd FOCS} (2022), 860--871.

\bibitem[KS81]{KS81}
Daniel~J.~Kleitman and James~B.~Shearer,
A monotonicity property of partial orders,
\emph{Stud.\ Appl.\ Math.}~\textbf{65} (1981), 81--83.

\bibitem[Pak24]{Pak24}
Igor~Pak, What is a combinatorial interpretation?, in
\emph{Open Problems in Algebraic Combinatorics},
Proc.\ Sympos.\ Pure Math.~\textbf{110}, AMS, Providence, RI, 2024, 191--260.

\bibitem[PR25]{PR25}
Igor~Pak and Colleen~Robichaux,
Signed combinatorial interpretations in algebraic combinatorics,
\emph{Algebr.\ Comb.}~\textbf{8} (2025), 495--519.

\bibitem[PS26]{PS26}
Igor~Pak and Zachary~Slonim,
Almost all Kronecker coefficients have a combinatorial interpretation,
preprint (2026), 27~pp.,
\href{https://arxiv.org/abs/2612.28645}{\texttt{arXiv:2612.28645}}.

\bibitem[Riv82]{Riv82}
Ivan~Rival (ed.), \emph{Ordered Sets} (Banff, 1981),
NATO Adv.\ Study Inst.\ Ser.~C~\textbf{83},
D.~Reidel, Dordrecht, 1982, 966~pp.

\bibitem[She80]{She80}
Lawrence~A.~Shepp,
The FKG inequality and some monotonicity properties of partial orders,
\emph{SIAM J.\ Algebraic Discrete Methods}~\textbf{1} (1980), 295--299.

\bibitem[She82]{She82}
Lawrence~A.~Shepp,
The XYZ conjecture and the FKG inequality,
\emph{Ann.\ Probab.}~\textbf{10} (1982), 824--827.

\bibitem[Val79]{Val79}
Leslie~G.~Valiant, The complexity of computing the permanent,
\emph{Theoret.\ Comput.\ Sci.}~\textbf{8} (1979), 189--201.

\bibitem[Win82]{Win82}
Peter~M.~Winkler, Average height in a partially ordered set,
\emph{Discrete Math.}~\textbf{39} (1982), 337--341.

\end{thebibliography}
}
\end{document}